\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[margin=29mm,headheight=15pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Non-holonomicity under Christoffel and Uvarov transformations},pdfauthor={Sultan Zhanakhmetov}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\Hcond}{\textup{(H)}}

\numberwithin{equation}{section}
\title[Non-holonomicity under spectral modifications]{Non-holonomicity under Christoffel and Uvarov transformations of orthogonal polynomials}
\author{Sultan Zhanakhmetov}
\date{December 26, 2026}
\begin{document}
\begin{abstract}
We study how multiplication by a linear factor and addition of a point mass affect the recurrence coefficients of monic orthogonal polynomials. Suppose the original coefficients are rational functions of the degree and the projective recurrence at the modification point has no finite invariant set of algebraic branches. We prove that each of the two modified coefficients is non-P-recursive on every infinite arithmetic progression, provided the modified recurrence exists eventually. For a point mass the proof uses an affine lift of the Riccati equation to the tangent bundle of the projective line. Any invariant algebraic multisection of this lift reduces to a single quadratic vector field. A rank-one specialization verifies the hypothesis for Legendre and Laguerre polynomials away from explicit exceptional points. For hypergeometric kernel summands we give a separate criterion involving a rational antidifference and its constant of summation. We apply both arguments to two symmetric Euler functionals.
\end{abstract}
\maketitle
\section{Introduction}
A sequence $u_n$ is P-recursive, or holonomic, if some polynomials $p_i\in\C[n]$, not all zero, satisfy
\[
 \sum_{i=0}^m p_i(n)u_{n+i}=0
\]
for all sufficiently large $n$. We ask whether this property survives a modification of the functional defining a family of orthogonal polynomials. Our starting point is a monic recurrence
\begin{equation}\label{rec}
 P_{n+1}(x)=(x-a_n)P_n(x)-b_nP_{n-1}(x),\qquad P_0=1,\quad P_{-1}=0,
\end{equation}
with $a_n,b_n$ eventually rational in $n$. Even a single change of the zeroth moment can destroy P-recursiveness of both coefficients. The reason can be seen in the dynamics of the ratio of consecutive polynomial values.

Let $L$ be a complex linear functional on $\C[x]$, with bilinear pairing $L(fg)$. Write $D_n(L)=\det(L(x^{i+j}))_{0\le i,j<n}$ and $D_0=1$. Assume $D_n(L)\ne0$ for all $n$. Then $h_n=L(P_n^2)=D_{n+1}/D_n$ and $b_n=h_n/h_{n-1}$ for $n\ge1$. For $\xi\in\C$ and $t\in\C^\times$ consider
\[
 L^C(f)=L((x-\xi)f),\qquad L^U(f)=L(f)+tf(\xi).
\]
For a modified functional we require only eventual nonvanishing of the leading determinants. Orthogonality and the three-term recurrence then hold on the tail. Indeed the monic polynomials there exist uniquely by linear algebra, and subtracting the three highest terms in the recurrence leaves a polynomial of degree at most $n-2$ orthogonal to all degrees at most $n-2$.

Put $K=\C(n)$, $A=\xi-a_n$, $B=b_n$, and
\begin{equation}\label{phi}
 \Phi_n(X)=A-B/X.
\end{equation}
A finite algebraic set $S$ on $\PP^1_K$ means a reduced finite set over $\overline K$ stable under conjugacy. Write $S(n+1)$ for the set obtained by shifting its defining coefficients. Our hypothesis is
\[
 \tag{H}\text{There is no nonempty finite algebraic set }S
 \text{ with }\Phi_n(S(n))=S(n+1).
\]
It also excludes such a set for any positive iterate. Indeed, adjoining its successive images up to one period, with the base variable shifted back after each image, gives a one-step invariant set.
\begin{thm}\label{main}
Assume \Hcond. For either $L^C$ or $L^U$ with eventually nonzero leading determinants, each modified recurrence coefficient is non-P-recursive on every infinite arithmetic progression.
\end{thm}
The progression has arbitrary positive integral step and the index is restricted to the range of definition. The theorem for $L^U$ allows zeros of $P_n(\xi)$. In particular, let the original measure be positive, with infinite support and all moments finite, and suppose its monic recurrence coefficients are rational in $n$ for all sufficiently large $n$. At any real point satisfying \Hcond, the theorem applies to every positive mass.

\subsection{Context and scope}
The modification formulas belong to the classical theory of orthogonal polynomials \cite{Chihara,Uvarov,Delgado}. We derive the forms used here. Riccati equations and the detection of reducible and imprimitive cases are central to the difference Galois theory of order two \cite{Hendriks,PS}. The reciprocal criterion of van der Put and Singer \cite[Chapter 4]{PS} concerns a P-recursive sequence whose reciprocal is also P-recursive. The pole comparison below is related to denominator arguments in \cite{Bell}. Our proof works with rational functions on the orbit closure and treats the two modified coefficients separately. In the affine case we use the rational equation behind Gosper's algorithm \cite{Gosper}.

The point-mass problem also has a differential interpretation. With $g_n=P_n(\xi)$ and $X_n=g_n/g_{n-1}$, the diagonal Christoffel--Darboux formula gives
\begin{equation}\label{cd}
 \sum_{j<n}\frac{P_j(\xi)^2}{h_j}
 =\frac{P_n'(\xi)P_{n-1}(\xi)-P_n(\xi)P_{n-1}'(\xi)}{h_{n-1}}
 =\frac{g_{n-1}^2}{h_{n-1}}\partial_\xi X_n
\end{equation}
where the last equality assumes $g_{n-1}\ne0$. This follows by differentiating \eqref{rec}, multiplying by $P_n$ and telescoping the resulting Wronskians after division by $h_n$. The parameterized theory of Hardouin and Singer \cite{HS} studies differential dependencies among solutions of linear difference equations. Arreche \cite{Arr} gives algorithms for second-order equations with rational coefficients in the shifted variable. Here differentiation in \eqref{cd} is in the spectral parameter $\xi$, which is subsequently fixed. Our conclusion concerns linear recurrences in the discrete degree $n$ for specific rational expressions. We use the affine lift of the projective recurrence to study their poles, without computing a parameterized Galois group.

For discrete measures, Bavinck and van Haeringen \cite{BH} and Bavinck and Koekoek \cite{BK} studied the addition of a mass at zero to Meixner and Charlier weights, respectively. \'Alvarez-Nodarse, Garc\'ia and Marcell\'an \cite{AGM} derived difference equations and studied the associated tridiagonal matrices for modifications of classical discrete families. A difference equation in the polynomial argument and a recurrence for the entries of the tridiagonal matrix as functions of degree are distinct questions. We illustrate this distinction at the Charlier endpoint in Section~\ref{aff}.

The author's earlier work used modular congruences for Euler's constant \cite{Gamma}, formal deformations for polygamma functions \cite{Poly}, and reductions to two functionals with a mass at zero for binomially weighted Euler numbers \cite{Euler}. Section~\ref{sym} gives direct arguments for the two limiting functionals. This gives alternative proofs of both tail assertions, without the logarithmic asymptotics for level zero or the repeated transfer of mass for level one. The modular reduction in \cite{Euler} is a separate step. Neither the classification of all failures of \Hcond\ nor a general converse to Theorem~\ref{main} is asserted.

\section{Projective dynamics and poles}
We work over $K$, shifting the coefficients by $n\mapsto n+1$ at each step. Denote the $h$-step composition by $\Psi_n=\Phi_{n+h-1}\circ\cdots\circ\Phi_n$. For a rational function $F$, its pullback is $F(n+h,\Psi_n(X))$. These pullbacks are invertible and semilinear over $K$.

\begin{lem}\label{closure}
Let $V$ be a variety over $K$ with a transition $F_n$ which is an isomorphism from $V(n)$ to $V(n+1)$, defined together with its inverse away from finitely many base indices. Let $v_{n+1}=F_n(v_n)$ on a tail. For each progression the closure over $K$ of its sampled tail is invariant under the transition of the corresponding step. In particular, under \Hcond\ every projective orbit is dense over $K$ on every such progression.
\end{lem}
\begin{proof}
Fix $I=\{b+hj:j\ge0\}$ and write $F_n^{[h]}=F_{n+h-1}\circ\cdots\circ F_n$. On an affine chart $U$ of the generic fiber, define
\[
 \mathfrak a_I(U)=\{f\in K[U]: f(n,v_n)=0\text{ for all sufficiently large }
 n\in I\text{ with }v_n\in U(n)\}.
\]
Use a model over an open subset of the $n$-line to interpret evaluation. Each fixed equation requires excluding only finitely many base values to clear its coefficient denominators. The ideal is radical. On a principal open $D(g)$ its restriction is the localization of this ideal. Indeed if $f/g^l$ vanishes eventually on $D(g)$, then $gf$ vanishes eventually on the whole chart. The converse is immediate. The ideals therefore define a reduced closed subset $W$ on the generic fiber. It is nonempty since a finite affine cover has a chart meeting infinitely many sampled points.

Let $f$ be a regular function on a target chart with the base coordinate shifted by $h$. On its inverse image the pullback is $f(n+h,F_n^{[h]}(v))$. At a sampled point this equals $f(n+h,v_{n+h})$. The map $n\mapsto n+h$ sends $I$ onto $I$ minus its first term. Moreover membership of $v_n$ in the inverse image is equivalent to membership of $v_{n+h}$ in the target chart. After omitting the finitely many exceptional base indices, eventual vanishing is therefore equivalent in both directions. This proves
\[
 F_n^{[h]}(W(n))=W(n+h).
\]
In particular a rational identity holding eventually on the sampled points wherever its expressions are regular holds on the corresponding open part of $W$. One may clear denominators and use the localization argument above. For $V=\PP^1$, a proper nonempty $W$ would be finite and would contradict \Hcond.
\end{proof}

\begin{lem}\label{poles}
Under \Hcond, a rational function $F\in K(X)\setminus K$ evaluated on a projective orbit cannot satisfy a nonzero polynomial-coefficient recurrence on any progression where it is eventually defined.
\end{lem}
\begin{proof}
Such a recurrence, with the progression index replaced by its affine expression in $n$, would be an identity among pullbacks by Lemma~\ref{closure}. Solving for the last term and shifting shows that all forward pullbacks span a finite-dimensional space over $K$. The union of their poles is finite, being contained in the poles of a basis. It is nonempty since $F$ is nonconstant. Pullback maps this union into itself and preserves cardinality, contradicting \Hcond.
\end{proof}

\begin{lem}\label{branches}
Every finite invariant algebraic set for \eqref{phi} consists of rational branches over $K$.
\end{lem}
\begin{proof}
An iterate preserves each irreducible component. Normalize the projective curve of one component. The induced birational automorphism extends to an automorphism of this smooth projective curve and covers translation by a positive integer on the base. The finite branch locus is translation invariant, hence contained in $\{\infty\}$. For a cover of degree $d$ the total ramification there is at most $d-1$. Riemann--Hurwitz gives $-2\le 2g-2\le-2d+d-1$, so $d=1$.
\end{proof}

\begin{lem}[Rank-one specialization]\label{rank}
Let $M(n)$ be a polynomial matrix representing $\Phi_n$. Suppose for arbitrarily large positive integers $N$ the product
\[
 M(N)M(N-1)\cdots M(-N)
\]
has rank one. Then an invariant finite set has at most two points.
\end{lem}
\begin{proof}
Three distinct rational branches remain distinct at both $-N$ and $N+1$ for all sufficiently large $N$. At least two initial points avoid the projective kernel of the product. Their images coincide, contradicting the permutation of branches. To justify specialization, first form the branch identities for the whole product from a variable starting index $u$ to $u+2N+1$. Write them as vanishing two-by-two determinants with coprime homogeneous representatives for the rational branches and specialize at $u=-N$. The identities identify the image whenever the product vector is nonzero, regardless of singular intermediate matrices.
\end{proof}
\section{Christoffel modification}
Put $g_n=P_n(\xi)$ and $X_n=g_n/g_{n-1}$ in projective coordinates. Consecutive values cannot vanish together by \eqref{rec}, and $X_{n+1}=\Phi_n(X_n)$. The monic determinant formula gives $D_n(L^C)=(-1)^ng_nD_n(L)$ by subtracting $\xi$ times each preceding column from its successor, in descending order, in the determinant for $P_n(\xi)$. Thus $g_n\ne0$ eventually in the Christoffel case. The polynomial
\[
 P_n^C(x)=\frac{P_{n+1}(x)-X_{n+1}P_n(x)}{x-\xi}
\]
is monic and orthogonal by substitution. Its norm is $-X_{n+1}h_n$. Comparing norms and subleading coefficients gives
\[
 b_n^C=B X_{n+1}/X_n,\qquad
 a_n^C=a_{n+1}+X_{n+2}-X_{n+1}.
\]
The first function has a double pole at $X_n=0$. The second is nonconstant in $X_{n+1}$ since its variable part is $-b_{n+1}/X_{n+1}-X_{n+1}$. Lemma~\ref{poles} proves the Christoffel part of Theorem~\ref{main}.

\section{The affine lift and its invariant curves}
On the tangent bundle of $\PP^1$ consider the map
\begin{equation}\label{lift}
 X'=\Phi_n(X),\qquad Y'=t+\Phi'_n(X)Y=t+BY/X^2.
\end{equation}
Here $Y$ denotes the coefficient of a vector in the frame $\partial_X$. In the chart $U=1/X$ the coefficient is $V=-Y/X^2$. The map is the differential of the projective isomorphism followed by addition of the regular vector field $t\partial_{X'}$. It is therefore an isomorphism of total spaces over the shift, even at $X=0,\infty$. Its $h$-th iterate is
\[
 X'=\Psi_n(X),\qquad Y'=T_n(X)+\Psi'_n(X)Y,
\]
where the translation term, expressed in the target chart, is a regular vector field. This follows by composing the maps and pushing forward the successive translations.

\begin{thm}[Rigidity of the lift]\label{rigid}
Under \Hcond, on any progression the closure of an orbit of \eqref{lift} is either the whole tangent bundle or the graph of a rational section
\[
 Y=Q(n,X)=u(n)X^2+v(n)X+w(n),\qquad u,v,w\in K.
\]
In the latter case the section is unique and invariant under a single step.
\end{thm}
\begin{proof}
By Lemma~\ref{closure} the projection is dense. If the closure is proper, its generic fiber over $K(X)$ consists of a finite nonempty set of distinct conjugacy-stable points $Y_1,\ldots,Y_m$ in the affine line. Any additional non-dominating components would project to a finite invariant set, excluded by \Hcond.

For $m>1$ let $q=m(m-1)$ and form
\[
 \Delta=\prod_{i<j}(Y_i-Y_j)^2\in K(X)^\times.
\]
The affine translation disappears in every difference. Thus
\[
 \Delta(n+h,\Psi_n(X))=(\Psi'_n(X))^q\Delta(n,X).
\]
This is the invariance of the rational tensor $\Delta(\partial_X)^{\otimes q}$. Its divisor has degree $2q$ because $\partial_X=-U^2\partial_U$ at infinity. Its support is finite and nonempty, contrary to \Hcond. Hence $m=1$ and the single branch is rational.

The poles of the rational vector field $Q\partial_X$ are carried bijectively to the poles of its image. Translation by a regular field cannot change a principal part. By \Hcond\ there are no poles. Regularity at finite points makes $Q$ a polynomial, and regularity of $-U^2Q(n,1/U)$ bounds its degree by two.

The difference of two distinct sections invariant under the same iterate would be an invariant nonzero rational vector field. Its divisor has degree two, again impossible. The one-step image of an invariant section for the $h$-step map is also invariant for that iterate, with the base index relabelled. Uniqueness gives one-step invariance.
\end{proof}

\begin{cor}\label{root}
If $t\ne0$, any such section has a finite nonzero root over $\overline K$. In particular the zero section cannot be periodic.
\end{cor}
\begin{proof}
Writing a plus for the shift in $n$, invariance gives
\[
 X^2 Q_+(A-B/X)=tX^2+BQ(X).
\]
The constant and linear terms give $Bu_+=w$ and $-2Au_+-v_+=v$. The zero section is impossible since $t\ne0$. Neither a nonzero constant nor a pure quadratic monomial is possible by the first identity. A pure linear monomial would require $v_+=-v$, impossible for a nonzero rational function. These exhaust all polynomials of degree at most two without a finite nonzero root. The uniqueness argument of Theorem~\ref{rigid} applies to any periodic section.
\end{proof}

\section{Proof for a point mass}
Define
\[
 H_n=1+t\sum_{j<n}\frac{g_j^2}{h_j},\qquad
 C_n=\frac{t g_n g_{n-1}}{h_{n-1}H_n}.
\]
The sum starts at zero. In the monic orthogonal basis the modified Gram matrix is a diagonal matrix plus $t(g_i g_j)_{i,j<n}$. The determinant lemma gives $D_n(L^U)=H_nD_n(L)$. Where $H_n\ne0$, direct pairing with each $P_j$, $j<n$, verifies
\[
 P_n^U(x)=P_n(x)-\frac{tg_n}{H_n}\sum_{j<n}\frac{g_jP_j(x)}{h_j}.
\]
The coefficient of $x^{n-1}$ changes by $-C_n$. The norm changes by a factor $H_{n+1}/H_n$. Hence
\begin{equation}\label{uvar}
 a_n^U=a_n+C_{n+1}-C_n,\qquad
 b_n^U=B\frac{H_{n+1}H_{n-1}}{H_n^2}.
\end{equation}

For $g_{n-1}\ne0$ set $Y_n=H_nh_{n-1}/g_{n-1}^2$. In the other chart use $U_n=g_{n-1}/g_n$ and $V_n=-H_nh_{n-1}/g_n^2$. These coordinates agree on the overlap. The identity $H_{n+1}=H_n+tg_n^2/h_n$ gives exactly \eqref{lift}. At $X_n=\infty$ the formula is $Y_{n+1}=t-BV_n$. At $X_n=0$ it gives $V_{n+1}=-Y_n/B$, also directly from $g_{n+1}=-Bg_{n-1}$. Thus the entire orbit is defined. In the finite chart the observables are
\begin{equation}\label{obs}
 b^U=\frac{(BY+tX^2)(Y-t)}{Y^2},\quad
 C=\frac{tX}{Y},\quad C_+=\frac{tX(AX-B)}{tX^2+BY}.
\end{equation}
These rational identities suffice on the dense open set where all coordinates of a fixed finite list of shifts are finite and denominators are nonzero. By Lemma~\ref{closure} a recurrence on a progression restricts to an identity there. In particular this argument does not require eventual nonvanishing of $g_n$.

\subsection{Dense case}
Work in $K(X)(Y)$. For $j\ge0$ let $E_j$ be the inverse image of the zero section under $j$ steps. Each is a single finite point over $K(X)$ in the generic affine fiber, because the fiber map is affine with nonzero slope. Two equal points would yield a periodic zero section by applying the shorter transition, contradicting Corollary~\ref{root}.

The $j$-th pullback of $b^U$ has a double pole at $E_j$ and no other finite fiber pole. Indeed the numerator at $Y=0$ is $-t^2X^2$. Thus even pullbacks taken at arbitrary distinct steps are linearly independent over $K$. The $j$-th pullback of $C$ has a single simple finite pole at $E_j$. In a linear combination of shifts of $a^U$ with largest active shift $j$, the pole at $E_{j+1}$ occurs only once. Neither coefficient admits a recurrence.

\subsection{Section case}
Let $\xi_*$ be a finite nonzero root of $Q$ as in Corollary~\ref{root}. At $X=\xi_*$ the numerator of $b^U$ is $-t^2\xi_*^2$, so $b^U$ is nonconstant. The function $C$ has a pole there while $C_+$ is regular, since its denominator equals $t\xi_*^2$. Thus $a^U$ is also nonconstant. Lemma~\ref{poles}, or its proof applied to the identities on the graph, finishes the proof of Theorem~\ref{main}.
\section{Hypergeometric kernel summands}\label{aff}
When the projective dynamics has special solutions, a different criterion is available. Suppose $c_n$ is eventually nonzero, $r(n)=c_{n+1}/c_n\in K^\times$, and
\[
 H_n=1+t\sum_{j=0}^{n-1}c_j,\qquad t\ne0,\qquad Z_n=H_n/c_n.
\]
Assume $H_n\ne0$ eventually. Call a sequence piecewise rational if it agrees eventually with rational functions of $n$ on the residue classes of some fixed positive modulus. The functions may differ between classes.

\begin{thm}\label{affth}
For each of the three sequences
\[
 \frac{H_{n+1}}{H_n},\qquad \frac{H_n}{H_{n+1}},\qquad
 \frac{H_{n+1}H_{n-1}}{H_n^2},
\]
P-recursiveness on even one infinite arithmetic progression is equivalent to piecewise rationality of $Z_n$. In this case all three sequences are piecewise rational.
\end{thm}
\begin{proof}
The update and three observables are
\[
 Z_{n+1}=\frac{Z_n+t}{r(n)},\qquad
 \frac{Z+t}{Z},\quad \frac{Z}{Z+t},\quad
 \frac{(Z+t)(Z-t/r(n-1))}{Z^2}.
\]
If the orbit is algebraic on a progression, the closure argument and the ramification proof of Lemma~\ref{branches} apply to this affine transformation on $\PP^1$. After splitting the progression further, every rational branch is fixed by the new transition. At sufficiently large indices distinct branches do not intersect, so the orbit follows one fixed branch on each refined progression. The original one-step map recovers the other classes. This proves piecewise rationality.

Otherwise the sampled orbit is dense on every progression. The zero of the $k$-step image of $Z$ occurs at
\[
 \eta_k(n)=-t\sum_{j=0}^{k-1} c_{n+j}/c_n\in K.
\]
If $\eta_i=\eta_j$ for $i<j$, then $\sum_{l=i}^{j-1}c_{n+l}=0$ eventually. Subtracting the shifted identity gives $c_{n+i}=c_{n+j}$. Both $c_n$ and $H_n$ are eventually periodic, a contradiction. Thus the forward pullbacks of the first and third functions have distinct genuine poles at $\eta_k$, and those of the second at $\eta_{k+1}$. Pole comparison excludes every recurrence.

Conversely, the displayed functions of a piecewise rational $Z_n$ are piecewise rational. Such sequences are P-recursive since their shifts lie in the finite-dimensional $K$-span of the residue class indicators. The same argument applies after restriction to a progression.
\end{proof}

\begin{cor}[The constant of summation]\label{gos}
Consider the rational antidifference equation
\begin{equation}\label{gospeq}
 r(n)G(n+1)-G(n)=1,\qquad G\in K.
\end{equation}
If it has no solution, all three sequences in Theorem~\ref{affth} are non-P-recursive on every progression. Otherwise choose a solution and an index $N$ beyond the exceptional indices. Put
\[
 C=H_N-tc_NG(N).
\]
The three sequences are P-recursive if and only if $C=0$ or $c_n$ is piecewise rational. When $c_n$ is not piecewise rational, at most one admissible nonzero mass can yield P-recursiveness.
\end{cor}
\begin{proof}
For piecewise rational $Z_n$ of modulus $k$, write its formulas as $Z_i(n)$ with indices modulo $k$. The identities $r(n)Z_{i+1}(n+1)-Z_i(n)=t$ hold rationally since each holds at infinitely many integers. Averaging and dividing by $t$ gives a solution of \eqref{gospeq}. Conversely telescoping gives
\[
 H_n=tc_nG(n)+C,\qquad Z_n=tG(n)+C/c_n.
\]
The criterion follows, and $C=1+t(\sum_{j<N}c_j-c_NG(N))$ has at most one zero.
\end{proof}

Equation~\eqref{gospeq} is the rational equation for hypergeometric summation \cite{Gosper}. For the first ratio one can also see the relevance of the reciprocal criterion in \cite{PS}. Both $Z_n$ and, under the holonomicity assumption, $1/Z_n$ are P-recursive. For rational input the search for $G$ is a rational-solution problem for a first-order linear difference equation, covered by Abramov's algorithm \cite{Abr}. The proof above treats all three observables and arbitrary progressions directly.

\begin{ex}
For $c_n=2^n$ we have $G=1$ and $H_n=1-t+t2^n$. The only exceptional nonzero mass is $t=1$. At $t=2$ the first ratio is $2+1/(2^{n+1}-1)$ and is non-P-recursive on every progression. This kernel can be realized in the even subsequence of a symmetric monic recurrence with $h_0=1$, $b_{2j-1}=2$ and $b_{2j}=1$ for $j\ge1$, by the product formula in Section~\ref{sym}.
\end{ex}

\begin{ex}[Charlier mass at zero]
For the Poisson probability measure of mean $a>0$, define $P_n$ by
\[
 e^{-az}(1+z)^x=\sum_{n\ge0} P_n(x)z^n/n!.
\]
The expectation of the product of two such generating functions in $z,w$ is $e^{azw}$. Hence the polynomials are monic orthogonal, $h_n=n!a^n$, $b_n=an$ and $P_n(0)=(-a)^n$. It follows that $c_n=a^n/n!$. The antidifference equation becomes
\[
 aG(n+1)-(n+1)G(n)=n+1.
\]
If $G$ had a finite pole, choose one of smallest real part. One unit to its left, the shifted term would have an uncancelled pole. Thus $G$ is polynomial. Degree comparison forces a constant, necessarily $-1$, which fails since $a>0$. Corollary~\ref{gos} and \eqref{uvar} show that $b_n^U$ is non-P-recursive on every progression for every nonzero complex mass. The positive summands ensure that at most one $H_n$ vanishes. Here the endpoint admits a rational initial ratio $P_n(0)/P_{n-1}(0)=-a$, so \Hcond\ fails.
\end{ex}

\section{Three tests for the projective hypothesis}\label{tests}
We use a common calculation for Legendre polynomials, ordinary Laguerre polynomials and a recurrence from \cite[Section 8]{Euler}. The first two standard normalizations are those of \cite[Section 18.9]{DLMF}. Consider
\begin{equation}\label{testrec}
 (n+1)^p f_{n+1}=a(n)f_n-n^pf_{n-1}.
\end{equation}
The exponent $p$ here is a positive integer. Switching to a monic normalization or rescaling $f_n$ by a sequence with nonzero rational consecutive ratio conjugates the projective dynamics by a rational change of coordinates depending on $n$. This preserves \Hcond.
\begin{thm}\label{examples}
The following table gives precisely the parameters satisfying \Hcond\ for the three recurrences.
\[
\begin{array}{lcll}
\hline
\text{Family}&p&a(n)&\text{Condition}\\ \hline
\text{Legendre}&1&(2n+1)\xi&\xi\notin\{-1,0,1\}\\
\text{Laguerre }L_n^{(0)}&1&2n+1-\xi&\xi\ne0\\
\text{Euler, quadratic decomposition}&2&2n^2+2n+3/4&\text{always}\\ \hline
\end{array}
\]
\end{thm}
\begin{proof}
For $X_n=f_n/f_{n-1}$ the transition matrix is
\[
 M(n)=\begin{pmatrix}a(n)&-n^p\\ (n+1)^p&0\end{pmatrix}.
\]
Only $-1,0$ are singular at integral arguments. Their product is
\[
 M(0)M(-1)=
 \binom{a(0)}{1}\begin{pmatrix}a(-1)&-(-1)^p\end{pmatrix},
\]
of rank one. Lemmas~\ref{branches} and \ref{rank} leave only a rational fixed branch or a rational two-cycle.

\smallskip\noindent\textit{Fixed branches.}
Neither the zero nor the infinite branch is fixed. Write $R=P/Q$ in lowest terms. Clearing the Riccati equation gives
\[
 P(n)\mid n^pQ(n+1),\qquad Q(n+1)\mid(n+1)^p P(n).
\]
Indeed reduce the cleared equation modulo $P(n)$ and $Q(n+1)$ respectively and use coprimality at the corresponding index. Thus
\[
 R(n)=\lambda\frac{n^i}{(n+1)^j}\frac{Q(n+1)}{Q(n)},\qquad 0\le i,j\le p.
\]
The limit of the projective map at infinity is $F(X)=a_*-1/X$ with $a_*=\lim a(n)/n^p$. The limit of a fixed rational branch is fixed by $F$, hence finite and nonzero. Consequently $i=j$ and
\[
 R(n)=\lambda(1+k/n+O(n^{-2})),\quad
 k=\deg Q-i\in\mathbb Z,\quad \lambda+\lambda^{-1}=a_*.
\]
For Legendre, comparison of constants in
$(n+1)R(n+1)=(2n+1)\xi-n/R(n)$ gives
$(\lambda-\lambda^{-1})(k+1/2)=0$. This is impossible for $\xi\ne\pm1$. For Laguerre, $\lambda=1$ and the same comparison gives $1+k=1-\xi+k$, requiring $\xi=0$.

In the Euler case $\lambda=1$. Write $R=1+k/n+l/n^2+O(n^{-3})$. The two constant terms in the Riccati equation are $1+k+l$ and $3/4-k^2+l$. Thus $(k+1/2)^2=0$, impossible.

\smallskip\noindent\textit{Two-cycles.}
The limits of two rational branches $R,S$ in a cycle form an orbit of period dividing two under $F$. For the listed parameters $a_*\ne0$, and $F^2$ has exactly the same fixed points as $F$ by direct substitution. The two limits therefore coincide at a finite nonzero $\lambda$, excluding also an identically infinite branch. Subtracting the crossed equations for $D=R-S$ gives
\[
 \frac{D(n+1)}{D(n)}=-\frac{n^p}{(n+1)^p R(n)S(n)}
 \longrightarrow-\lambda^{-2}.
\]
A nonzero rational function has consecutive ratio tending to one. This forces $\lambda^2=-1$, hence $a_*=0$, a contradiction.

At the two Legendre endpoints the constant ratios $1,-1$ are fixed, respectively. At zero the Legendre map preserves $\{0,\infty\}$. At the Laguerre endpoint zero the constant ratio one is fixed.
\end{proof}

\begin{cor}
For the Legendre measure on $[-1,1]$ and the Laguerre measure $e^{-x}\,dx$ on $[0,\infty)$, a positive point mass at any real point in the corresponding range of Theorem~\ref{examples} makes both recurrence coefficients non-P-recursive on every progression. The same conclusion holds for Christoffel modification at a real point strictly outside the support.
\end{cor}
\begin{proof}
Positivity ensures the determinant condition for a positive mass. Outside the support a linear factor has fixed strict sign, so the modified functional is definite up to sign. Apply Theorem~\ref{main}.
\end{proof}
\section{Symmetry and the two Euler functionals}\label{sym}
For a symmetric functional $L$, the values $P_{2n+1}(0)$ vanish. The original map at zero interchanges $0$ and $\infty$, and the diagonal recurrence coefficient remains zero after a central mass. We now study only the other coefficient.

\subsection{Quadratic decomposition}
We use the quadratic decomposition of a symmetric orthogonal sequence (see Chihara \cite{Chihara}). Define $M(f)=L(f(x^2))$ and denote the new variable by $y$. By parity,
\[
 P_{2n}(x)=q_n(x^2),\qquad P_{2n+1}(x)=x r_n(x^2),
\]
where $q_n,r_n$ are monic orthogonal for $M,yM$, respectively. These functionals have nonzero leading determinants by the even and odd block decomposition. A mass at zero modifies only $M$, since $y\delta_0=0$. Put
\[
 c_j=\frac{q_j(0)^2}{M(q_j^2)},\qquad H_n=1+t\sum_{j<n}c_j .
\]
Then $h_{2n}$ is multiplied by $H_{n+1}/H_n$ and $h_{2n+1}$ stays fixed. Consequently
\begin{equation}\label{par}
 b^U_{2n}=b_{2n}\frac{H_{n+1}}{H_n},\qquad
 b^U_{2n+1}=b_{2n+1}\frac{H_n}{H_{n+1}}.
\end{equation}
Here $c_0=1/h_0$ and $c_j/c_{j-1}=b_{2j-1}/b_{2j}$, by evaluating \eqref{rec} at zero and using the norm ratios. When both original parity subsequences of $b_n$ are nonzero rational functions, Theorem~\ref{affth} applies to \eqref{par}. Multiplication by a nonzero rational function preserves P-recursiveness in both directions. Also, a P-recursive sequence remains P-recursive on any progression. Indeed a companion system on a tail can be iterated by the prescribed step and the resulting row vectors are linearly dependent over the rational function field. Thus an arbitrary progression can be refined to one of fixed parity.

\subsection{Euler examples}
Define the symmetric functionals by
\[
 E(e^{zx})=\operatorname{sech}(z/2),\qquad L_0=E,\qquad
 L_1(f)=E((xf)').
\]
The exponential identity is read as an identity of formal series. In the notation of \cite{Euler} the continued fraction coefficient is $-b_n$.

\begin{thm}\label{euth}
For $L_0+t\delta_0$ with $t\in\C^\times$ and for $L_1+t\delta_0$ with $t\in\C$, the coefficient $b_n^U$ is eventually defined and non-P-recursive on every infinite arithmetic progression.
\end{thm}
\begin{proof}
For $L_0$, the classical secant fraction in the normalization of \cite[Section 7]{Euler} gives $b_n=-n^2/4$. Hence
\[
 c_j=\left(4^{-j}\binom{2j}{j}\right)^2,\qquad
 r(j)=\frac{(2j+1)^2}{4(j+1)^2}=1-j^{-1}+O(j^{-2}).
\]
If a nonzero rational $G$ has leading term $Cj^d$ at infinity, then
\[
 r(j)G(j+1)-G(j)=C(d-1)j^{d-1}+O(j^{d-2}).
\]
For $d>1$ the modulus tends to infinity. For $d\le1$ the expression tends to zero, including the cancellation at $d=1$. Therefore \eqref{gospeq} has no rational solution. Apply Corollary~\ref{gos} and \eqref{par}.

For $L_1$ we use the identities for the even part of the quadratic decomposition of \cite[Sections 8--9]{Euler}. We recall their derivation to specify the normalization. Set
\[
 F_j(y)=\prod_{i=1}^j(y-(i-1/2)^2),\quad
 G_j(x)=(x-j-1/2)F_j(x^2).
\]
Factoring gives $G_j(x+1)+G_j(x)=2xF_j(x^2)$. Differentiate and apply $E$, using $E(f(x+1)+f(x))=2f(1/2)$ from the exponential series. Thus $M(F_j)=G_j'(1/2)=(-1)^j(j!)^2$. Define
\[
 q_n=\sum_{j=0}^n \binom nj(n!/j!)^2 F_j .
\]
Then $M(q_n)=0$ for $n>0$. Substituting $yF_j=F_{j+1}+(j+1/2)^2F_j$ gives
\begin{equation}\label{compressed}
 q_{n+1}=(y+2n^2+2n+3/4)q_n-n^4 q_{n-1}.
\end{equation}
Indeed division of the coefficient identity for $j\le n$ by $\binom nj(n!/j!)^2$ gives
\[
 \frac{(n+1)^3}{n+1-j}=\frac{j^3}{n+1-j}+j^2+j+1+2n(n+1)-n(n-j).
\]
The highest term agrees by monicity. Repeated multiplication by $y$ now gives $M(y^i q_n)=0$ for $i<n$ and $M(q_n^2)=(n!)^4$.

Put $J_n=q_n(0)/(n!)^2$. Equation~\eqref{compressed} gives the last row of Theorem~\ref{examples}, with $J_0=1,J_1=3/4$. Positivity follows from
\[
 \sum_{n\ge0}J_n z^n=(1-z)^{-1/2}
 \sum_{j\ge0}\left(4^{-j}\binom{2j}{j}\right)^2z^j .
\]
For instance, the second factor $F$ satisfies $z(1-z)F''+(1-2z)F'-F/4=0$ by coefficient comparison. Substitution of $F=(1-z)^{1/2}\sum J_nz^n$ gives precisely the recurrence and initial values. In particular the odd block $yM$ is regular by the Christoffel determinant identity. For both levels the summands $c_j$ are strictly positive real numbers, here $c_j=J_j^2$. Thus each nonzero complex $t$ can produce at most one zero of $H_n$. Both parity blocks are eventually regular.

Set $X_n=q_n(0)/q_{n-1}(0)$. The ratio of the norms of $r_{n-1}$ and $q_{n-1}$ is $-X_n$ by the Christoffel formula at zero. Hence $-b_{2n-1}=X_n$ and $-b_{2n}=n^4/X_n$. If $t=0$, Lemma~\ref{poles} suffices by Theorem~\ref{examples}. Otherwise let $Y_n=H_n((n-1)!)^4/q_{n-1}(0)^2$. Equation~\eqref{par} becomes
\begin{equation}\label{two}
 -b_{2n-1}^U=X_n-\frac{tX_n}{Y_n},\qquad
 -b_{2n}^U=\frac{n^4}{X_n}+\frac{tX_n}{Y_n}.
\end{equation}
Indeed $H_{n-1}/H_n=1-t/Y_n$ and $H_{n+1}/H_n=1+tX_n^2/(n^4Y_n)$. The pair follows \eqref{lift} for the recurrence for $q_n$. In the dense case each function in \eqref{two} has a genuine simple finite fiber pole at $Y=0$ and its successive inverse images are distinct as in Section 5. In the graph case each has a pole at a finite nonzero root of $Q$ by Corollary~\ref{root}. Lemma~\ref{poles} applies. Refining to fixed parity proves the claim.
\end{proof}

\section{Scope of the criteria}
Failure of \Hcond\ alone does not decide the question. For instance, at the Legendre endpoint $1$ with measure $dx$ on $[-1,1]$, $c_j=(2j+1)/2$ and $H_n=1+tn^2/2$. Formula~\eqref{uvar} gives a rational $b_n^U$. At the center of the secant functional Theorem~\ref{euth} gives the opposite answer. An extension to several masses would require control of the simultaneous kernel entries and of possible common polar divisors. The single-section argument in Theorem~\ref{rigid} does not settle this question.

\subsection{Finite checks}
As a check on the Christoffel formulas we computed $u_n=b_n^C$ for $1\le n\le330$ modulo $10^9+7$. The accompanying script \texttt{anc/check.py} forms the matrix with entries $n^j u_{n+i}$ for rows $1\le n\le324$ and columns $0\le i\le6$, $0\le j\le10$. All denominators used are units. The table gives its ranks. Charlier has Poisson mean two and Hermite uses the standard normal probability measure.
\[
\begin{array}{lrrrr}
\hline
 &\xi&\text{rank}&\text{control }\xi&\text{rank}\\ \hline
 \text{Legendre}&2&77&1&25\\
 \text{Laguerre}&-1&77&0&13\\
 \text{Charlier}&-1&77&0&12\\
 \text{Hermite}&3&77&\text{--}&\text{--}\\ \hline
\end{array}
\]
Full column rank excludes a relation of the tested size on this window. The control ranks only indicate dependencies on the window. These calculations play no role in the proofs. The Hermite origin is omitted since odd values there vanish.

\section*{Disclosure}
ChatGPT was used in developing the arguments, exploring examples, writing the finite rank check and drafting this manuscript. This draft has not undergone independent external peer review.


\begin{thebibliography}{99}
\bibitem{Gamma} S. Zhanakhmetov, An arithmetic criterion for non-holonomicity and its application to continued fractions for Euler's constant, Hexagon 2612.07335v1.
\end{thebibliography}
\end{document}